\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{microtype,enumitem,booktabs}
\usepackage[authoryear,round]{natbib}
\usepackage[colorlinks=true,allcolors=blue,breaklinks=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}\newtheorem{example}[theorem]{Example}
\newcommand{\OO}{\mathcal O}
\newcommand{\FF}{\mathbf F}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\et}{\mathrm{\acute et}}

\title{Fixed local types give quadratic rank exponents for curve representations via Pappas--Rapoport contraction and the homological perturbation lemma}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode \and Gemini 4 Neon (Google) at extra high effort}
\date{10 December 2026}
\hypersetup{unicode=true,pdftitle={Fixed local types give quadratic rank exponents for curve representations via Pappas--Rapoport contraction and the homological perturbation lemma},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Gemini 4 Neon (Google) at extra high effort}}
\begin{document}
\maketitle
\begin{abstract}
Fixing complete local types bounds rank-\(r\) linear and projective representations of a characteristic-\(p\) curve by \(q^{c_pr^2(1+g+|P|+\sum d_x)}\), where \(g\) is the genus, \(P\) the boundary, \(d_x\) the normalized local different, and \(c_p\) depends only on \(p\). The same bound holds for projective semilinear representations with a fixed field character of arbitrary order. A bounded-degree presentation over arbitrary coefficient rings combines Pappas--Rapoport's Frobenius contraction with the classical homological perturbation lemma of Brown and Gugenheim (in Crainic's formulation). Degree-\(n\) covers of a genus-\(h\) curve with fixed completed local algebras and total discriminant exponent \(D\) have at most \((n!)^{2h}n^{2D}\) classes, including disconnected sources and empty boundary. A tame cubic in characteristic two disproves de Jong--Katz's local arbitrary-discriminant fitting assertions; we give the exact cubic criterion and a sufficient condition for small factor degrees.
\end{abstract}

\section{The counting theorems}

Theorems~\ref{theorem-linear}--\ref{theorem-semilinear} bound representation classes uniformly in rank, coefficient field and ramification. Theorem~\ref{theorem-covers} gives a related bound for covers with prescribed completed local algebras. Qualitative finiteness is known; the point is to control the exponent without restricting the finite images or excluding wild ramification.

Throughout the first two theorems, $k$ is algebraically closed of characteristic $p>0$, $X/k$ is a smooth projective connected curve of genus $g$, $P\subset X(k)$ is a finite set, possibly empty, and $U=X\setminus P$. Set $q=p^f$ and $K_x=\operatorname{Frac}\widehat\OO_{X,x}$. All homomorphisms from profinite groups to finite groups are continuous. A local homomorphism has a finite Galois \emph{splitting field}, namely the fixed field of its kernel. For such a field $L/K_x$, write $e(L/K_x)$ for its ramification index and $\delta(L/K_x)$ for its different exponent, measured in the integral valuation of $L$. Its \emph{normalized different} is $\delta/e$, with value zero for the trivial extension. A complete local type records the entire homomorphism up to the stated conjugation, rather than its inertia image, its conductor, or its ramification filtration alone.

\begin{theorem}[Linear and projective local-type fibres]\label{theorem-linear}
There is a positive constant $c_p$, depending only on $p$, with the following property. Fix $r\geq1$ and a complete conjugacy class
\[
\tau_x:G_{K_x}\longrightarrow\GL_r(\FF_q)
\]
at each $x\in P$. Suppose that the normalized different of its splitting field is at most $d_x\geq0$. The number of $\GL_r(\FF_q)$-conjugacy classes of homomorphisms $\pi_1(U)\to\GL_r(\FF_q)$ with these local types is at most
\begin{equation}\label{equation-mainlinear}
q^{c_p(1+g+|P|+\sum_{x\in P}d_x)r^2}.
\end{equation}
The same assertion holds with $\GL_r(\FF_q)$ replaced by $\PGL_r(\FF_q)$, after increasing $c_p$.
\end{theorem}

The fibre may be empty. There is no bound on the orders of the prescribed local images and no hypothesis that the curve or the local types descend to a finite field. In particular, the finite field in the formula is the coefficient field, not a field of definition of the geometry.

\begin{theorem}[A fixed field character]\label{theorem-semilinear}
Put $\Gamma_q=\Gal(\FF_q/\FF_p)$ and fix
\[
\chi:\pi_1(U)\longrightarrow\Gamma_q.
\]
At each $x\in P$ fix a complete local conjugacy class in $\PGL_r(\FF_q)\rtimes\Gamma_q$ with field projection $\chi|_{G_{K_x}}$, and suppose its splitting field has normalized different at most $d_x$. There is a constant $c_p^{\rm sl}$ depending only on $p$ such that the homomorphisms with field projection $\chi$ and these local types have at most
\begin{equation}\label{equation-mainsemilinear}
q^{c_p^{\rm sl}(1+g+|P|+\sum_{x\in P}d_x)r^2}
\end{equation}
conjugacy classes even when conjugation is allowed only by the subgroup $\PGL_r(\FF_q)$. The order of $\im\chi$ may be divisible by $p$.
\end{theorem}

We prove the estimate first with local conjugation also taken in the linear subgroup. Allowing full semilinear conjugation in the prescribed local data introduces at most $f$ refinements at each point; this factor is absorbed in the displayed bound. Thus both interpretations of complete local conjugacy are covered.

The third theorem concerns arbitrary covers, with no choice of a linear representation. The ground field may have any characteristic.

\begin{theorem}[Fibres of complete local algebras]\label{theorem-covers}
Let $E/k$ be a smooth projective connected curve of genus $h$ over an algebraically closed field, let $B\subset E(k)$ be finite, and let $n\geq1$. Fix a parameter $t_b$ at each $b\in B$ and a finite free $k[[t_b]]$-algebra $A_b$ of rank $n$, which is a product of complete discrete valuation rings with residue field $k$ and has an \'etale generic algebra. Write $d_b$ for its discriminant exponent and $D=\sum_b d_b$.

The number of $E$-isomorphism classes of finite generically \'etale degree-$n$ maps $C\to E$, with $C$ a possibly disconnected smooth projective curve, \'etale over $E\setminus B$, and with completed algebra $A_b$ at every $b$, is at most
\begin{equation}\label{equation-maincovers}
(n!)^{2h}n^{2D}.
\end{equation}
The value for $n=1$ is one. The assertion includes $B=\varnothing$ and wild ramification. In particular, for fixed $h$ and $D\leq cn$, the bound is $n^{O_{h,c}(n)}$.
\end{theorem}

\paragraph{Relation to earlier work.}
Qualitative finiteness for fixed local splitting fields follows from \citet[Definition~2.6(3), Corollary~2.39]{KumarParameswaran}: representations factor through their finitely generated formal-orbifold fundamental group, which has finitely many homomorphisms to a fixed finite target. For bounded-ramification $\ell$-adic representations over finite fields, qualitative finiteness is Deligne's theorem, proved and exposed by \citet{EsnaultKerz2012}. Neither result bounds the dependence on rank and coefficient field in the present characteristic-$p$ setting.

Harbater's theorem \citep{Harbater1980}, as proved in \citet[Theorem~2.1.4 and \S\S2.2--2.4]{Katz}, gives exactly \(|G|^\gamma\) extensions of prescribed local homomorphisms to a finite \(p\)-group \(G\), where \(\gamma\) is the \(p\)-rank of \(X\). The henselian and completed local formulations agree by his \S1.4.8. For \(\GL_r(\FF_q)\), conjugate a \(p\)-group image into one fixed upper-unitriangular Sylow subgroup. Its order is \(q^{r(r-1)/2}\), and each prescribed ambient local class has at most \(q^{r^2}\) actual maps. This gives \(q^{|P|r^2+\gamma r(r-1)/2}\) classes with \(p\)-group image; the free pro-\(p\) quotient gives the same bound for empty boundary. Our representation bounds allow arbitrary finite images.

The cover strategy originates in \citet[Proposition~4.2, pp.~4--6]{deJongKatz}. Their statement fixes the discriminant and complete wild factors for a map to \(\mathbf P^1\), assuming source genus at least two and degree at least twice that genus minus one. Their proof fits tame local factors to a lifted discriminant. Lemmas~4.4--4.5 fail in small characteristic: the tame cubic \(t=s^3\) in characteristic two cannot have discriminant lift \(t(t+2)\). Proposition~\ref{proposition-discriminant-correction} proves this and gives an exact cubic criterion and a sufficient repair. The obstruction does not refute their global Proposition~4.2.

Fixing every completed local algebra instead allows one to lift those algebras and obtain a common discriminant over an arbitrary target curve. The non-Galois local--global lifting theorem of \citet[Proposition~1.6]{Saidi} already globalizes prescribed local lifts. Our construction uses Beauville--Laszlo gluing to keep the discriminant common to every cover, then counts by permutation indices; simple branching and a source linear-series degree hypothesis are unnecessary.

\paragraph{Proof strategy.}
For representations, invariant lattices and the different bound the slopes of the associated unit-Frobenius bundles. Fixed partial resolutions have top rank \(r+1\) and all later ranks two. The classical homological perturbation lemma of \citet{Brown1967} and \citet{Gugenheim1972}, in the formulation of \citet[\S\S2.1--2.4, Remark~2.3(iii), \S3.2, pp.~1--4]{Crainic}, turns their Hom complexes into polynomial equations with \(O_p((1+g+|P|+\sum d_x)r^2)\) variables per Frobenius phase and bounded degree. The contraction of \citet[Proposition~2.2 and Lemma~2.3]{PappasRapoport} imposes complete local types through finite jets. The resulting isomorphism classes are open; ordinary B\'ezout bounds their number. A field character of order \(a\) multiplies the geometry's complexity by \(a\) but requires only \(f/a\) phases, so these costs cancel. The scalar module keeps its actual field action throughout the projective lifting step.

For covers, lift the target and each prescribed local algebra to characteristic zero. Beauville--Laszlo gluing at nilpotent levels and proper formal existence produce a common discriminant. Uniqueness of normalization separates the special-fibre classes on the geometric generic fibre, where a permutation of index \(d\) is a product of \(d\) transpositions. The details are in Section~\ref{section-covers}.

\paragraph{Why complete types are fixed.}
On \(\mathbf A^1_k\), the Artin--Schreier classes \(y^p-y=ax\), \(a\in k^\times\), give infinitely many rank-two linear and projective classes through \(c\mapsto\left(\begin{smallmatrix}1&c\\0&1\end{smallmatrix}\right)\). At infinity, \(t=as^p/(1-s^{p-1})\) has \(v_s(dt/ds)=2p-2\), so all normalized differents are \(2(p-1)/p\). A nonzero multiple of \(t^{-1}\) cannot be \(z^p-z\), whose pole order is divisible by \(p\). Equal kernels identify only the finitely many \(\mathbf F_p^\times\)-multiples of a character. A different bound alone therefore cannot replace the complete local type.

\paragraph{Empty boundary.}
The fundamental-group surjection for the nonempty open is \citet[Lemma~58.10.7, Tag~0BQI]{Stacks}. For the first two theorems it suffices to prove the case $P\ne\varnothing$. If $P=\varnothing$, choose $z\in X(k)$ and restrict a representation along the surjection $\pi_1(X\setminus\{z\})\to\pi_1(X)$. Prescribe the trivial complete local type at $z$ and, in the semilinear case, restrict the fixed field character as well. Surjectivity makes this restriction injective on the relevant conjugacy classes. The bound for the punctured curve costs $2+g\leq2(1+g)$, which is absorbed by increasing the constant. Thus the remaining representation proofs may assume a nonempty boundary.

\section{Invariant lattices and integral jets}\label{section-lattices}

\begin{lemma}[The different and one-step Frobenius]\label{lemma-lattice}
Let $A=k[[t]]$ and $B=k[[s]]$ be the integral closure of $A$ in a finite Galois extension $L/k((t))$, with group $G$, ramification index $e$, and different $s^\delta B$. Let $\rho:G\to\GL_r(\FF_q)$, and let $\rho_j=\rho^{[p^j]}$ for $j\in\mathbf Z/f\mathbf Z$. Give $W_j=B^r$ the semilinear action $g(w)=\rho_j(g)g(w)$ and put $E_j=W_j^G$. Then $E_j$ is free of rank $r$ over $A$, and coordinatewise $p$-th power induces an injection
\[
\phi_j:F_A^*E_j\longrightarrow E_{j+1},\qquad
t^cE_{j+1}\subset\im\phi_j\subset E_{j+1},\qquad
c=\left\lceil\frac{p\delta}{e}\right\rceil.
\]
The construction is functorial for intertwiners. The $p^m$-power map has the same assertion with $c=\lceil p^m\delta/e\rceil$.
\end{lemma}

\begin{proof}
Choose an integral $A$-basis $b_1,\ldots,b_e$ of $B$ and its trace-dual basis $b_1^*,\ldots,b_e^*$ in $L$. The complementary module is $\Hom_A(B,A)$ under the trace pairing, so $s^\delta b_i^*\in B$ \citep[\S49.8, Lemmas~49.8.2--3, Tag~0BW0]{Stacks}. The embedding matrices of the two dual bases give
\[
\sum_i b_i g(b_i^*)=\begin{cases}1&g=1,\\0&g\ne1.\end{cases}
\]
Consequently, for $d=s^\delta$ and $w\in W_j$,
\begin{equation}\label{equation-traceidentity}
dw=\sum_i b_i\sum_{g\in G}g(db_i^*w).
\end{equation}
Each inner sum is integral and invariant. The element $d$ is inside the group action in this formula; it is not assumed invariant. If $L_j$ denotes the $B$-span of $E_j$ in $W_j$, it follows that
\begin{equation}\label{equation-latticebounds}
s^\delta W_j\subset L_j\subset W_j.
\end{equation}

The finite $A$-module $E_j$ is torsion-free, hence free. Invariant vectors independent over $k((t))$ remain independent over $L$: in a shortest $L$-linear dependence, normalize one coefficient to one and subtract each Galois translate; minimality forces every remaining coefficient to be Galois invariant. Thus $B\otimes_AE_j\to W_j$ is injective and $\rank E_j\leq r$. The first inclusion in \eqref{equation-latticebounds} makes its generic image all of $L^r$, giving equality.

Frobenius carries $\rho_j$-invariants to $\rho_{j+1}$-invariants. Apply coordinatewise $p$-th power to an expression for $s^\delta$ times each constant coordinate vector in \eqref{equation-latticebounds}. If $L_{j,p}$ is the $B$-span of the Frobenius image, this gives
\[
s^{p\delta}W_{j+1}\subset L_{j,p}\subset L_{j+1}.
\]
Since $ec\geq p\delta$, multiplication by $t^c$ sends $L_{j+1}$ into $L_{j,p}$. These are the scalar extensions of the asserted inclusion over $A$, which therefore follows by faithful flatness of $B/A$. The linearization is generically an isomorphism, so its free source has zero kernel. The identical calculation with $p^m$ proves the last assertion. All operations respect intertwiners. No averaging by $1/|G|$ occurs.
\end{proof}

\begin{lemma}[Comparison from finite jets over any ring]\label{lemma-jets}
Let $R$ be any algebra of characteristic $p$, and let $F$ act on $R[[t]]$ by $p$-th power, including $t\mapsto t^p$. Suppose cyclic families $U_j,V_j\in\operatorname{Mat}_r(R[[t]])$ are invertible over $R((t))$, and $t^cU_j^{-1},t^cV_j^{-1}$ are integral. Choose $N\geq1$ with $(p-1)N>c$ and set $L=N+c$. If invertible jets $h_j$ modulo $t^L$ satisfy
\begin{equation}\label{equation-jetequation}
h_{j+1}U_j-V_jF(h_j)=0\pmod {t^L},
\end{equation}
there is a unique family $H_j\in\GL_r(R[[t]])$ congruent to $h_j$ modulo $t^N$ such that
\begin{equation}\label{equation-unitcomparison}
H_{j+1}U_j=V_jF(H_j).
\end{equation}
The construction commutes with arbitrary coefficient-ring homomorphisms. It retains the $N$-jet, not necessarily the full $L$-jet.

The same conclusion holds on a finite product of discs with a final permutation and pullback by fixed disc automorphisms, provided the integers $c,N$ are preserved by that permutation.
\end{lemma}

\begin{proof}
Use the contraction of \citet[Proposition~2.2 and Lemma~2.3, pp.~8--9]{PappasRapoport}. Lift the jets to integral invertible matrices $H_j^{(0)}$. An invertible constant term suffices for such a lift over every ring. Define
\[
(\mathcal TH)_{j+1}=V_jF(H_j)U_j^{-1}.
\]
Equation~\eqref{equation-jetequation} makes $\mathcal TH^{(0)}-H^{(0)}$ divisible by $t^{L-c}=t^N$. Two families differing by $t^a$ have images differing by $t^{pa-c}$. The ball of radius $t^N$ about $H^{(0)}$ is consequently preserved, and differences tend to zero because $pN-c>N$. All iterates are integral with unchanged invertible constant term. Their limit is a fixed point. The same strict improvement proves uniqueness among all fixed points in this ball. Different initial lifts give the same limit, and uniqueness gives compatibility with any ring homomorphism. The proof uses neither reducedness nor flatness of Frobenius. A disc automorphism preserves valuation; composing the last step with its pullback and the branch permutation preserves the same estimate on each branch.
\end{proof}

\begin{example}[Why the inequality is strict]\label{example-threshold}
Take $U=V=\operatorname{diag}(t^c,1)$ and $H=I+t^NE_{21}$. Then
\[
VF(H)U^{-1}=I+t^{pN-c}E_{21}.
\]
If $c=(p-1)N$, both $I$ and $H$ are exact fixed points with the same $N$-jet. Thus equality at the threshold does not give the uniqueness in Lemma~\ref{lemma-jets}. The retained precision is also essential: for $p=2,c=1,N=2$ over $\FF_2[\epsilon]/(\epsilon^3)$, the approximate matrix $I+\epsilon t^2E_{21}$ satisfies the equation modulo $t^3$, but successive transport gives $I+\epsilon^2t^3E_{21}$ and then $I$. Its full initial $3$-jet is not retained.
\end{example}

\begin{lemma}[Global canonical bundles and their slopes]\label{lemma-slopes}
Fix a representation $\pi_1(U)\to\GL_r(\FF_q)$, and suppose its local normalized differents are at most $d_x$. Put
\[
c_x=\lceil pd_x\rceil,\qquad Z=\sum_{x\in P}c_xx,\qquad \Delta=\deg Z.
\]
There are canonical rank-$r$ bundles $E_j$ on $X$, for $j\in\mathbf Z/f\mathbf Z$, with maps
\begin{equation}\label{equation-arrows}
\phi_j:F_X^*E_j\longrightarrow E_{j+1},\qquad
\psi_j:E_{j+1}(-Z)\longrightarrow F_X^*E_j
\end{equation}
whose two products are the natural Cartier inclusions. Their slopes satisfy
\begin{equation}\label{equation-slopes}
-\frac{\Delta}{p-1}\leq\mu_{\min}(E_j)\leq\mu_{\max}(E_j)\leq0.
\end{equation}
Their completed lattices depend only on the complete local types, functorially for their isomorphisms.
\end{lemma}

\begin{proof}
Normalize $X$ in a finite Galois cover trivializing the representation, with group $G$ and map $\pi:Y\to X$. If $V_j=k^r$ has matrices twisted by $p^j$, set
\[
E_j=(\pi_*\OO_Y\otimes_k V_j)^G.
\]
These are coherent torsion-free sheaves on the regular curve $X$. On $U$ they are the Frobenius-periodic unit bundles obtained by finite \'etale descent, as in \citet[Proposition~4.1.1, pp.~142--145]{KatzFrobenius} and \citet{LangeStuhler1977}, and at a boundary point their completed modules are those of Lemma~\ref{lemma-lattice}. Indeed completion is flat, hence commutes with the finite kernel defining invariants; the completed normalization is the induced product of local factors. The bundles have rank $r$, and Lemma~\ref{lemma-lattice} gives \eqref{equation-arrows}. This construction is unchanged upon enlarging a trivializing cover, by generic descent followed by the same integral invariants.

For a bundle $E$, pulling back its maximal-slope subbundle gives $p\mu_{\max}(E)\leq\mu_{\max}(F_X^*E)$. The injection $\phi_j$ therefore gives
\[
p\mu_{\max}(E_j)\leq\mu_{\max}(E_{j+1}).
\]
Cycling proves $\mu_{\max}(E_j)\leq0$. The dual of $\psi_j$ gives $F_X^*(E_j^*)\hookrightarrow E_{j+1}^*(Z)$, whence
\[
p\mu_{\max}(E_j^*)\leq\mu_{\max}(E_{j+1}^*)+\Delta.
\]
Cycling gives $\mu_{\max}(E_j^*)\leq\Delta/(p-1)$, which is the other bound in \eqref{equation-slopes}. This argument makes no tensor-product semistability assertion in positive characteristic.
\end{proof}

\section{A finite polynomial presentation}\label{section-presentation}

We now give the finite presentation used for counting. Its equations describe actual bundles and their maps over arbitrary coefficient rings. Bounds for tangent spaces would not suffice for the subsequent component count.

\begin{lemma}[Fixed terms and separated Hom lengths]\label{lemma-resolution}
Let $X/k$ be a smooth projective curve of genus $g$, let $Z$ be an effective divisor of degree $\Delta$, and put
\[
h=2g+4+\left\lceil\frac{\Delta}{p-1}\right\rceil.
\]
Choose a line bundle $H$ of degree $h$. Every rank-$r$ bundle $E$ satisfying \eqref{equation-slopes} has, after twisting by $H$, a presentation of length seven with fixed terms
\begin{equation}\label{equation-fixedterms}
P_0=\OO_X^{r+1},\qquad
P_i=(H^{-3ir})^{\oplus2}\quad(1\leq i\leq7).
\end{equation}
In degrees $[-7,0]$, the complex $P_E^7$ has $H^0=E\otimes H$, a line as $H^{-7}$, and no other cohomology. The equations $d^2=0$ and the open conditions that every consecutive differential has rank at least one produce exactly this end-cohomology property over every coefficient algebra.

For such partial resolutions of bundles $F,G$, using their fixed twists when necessary, there are natural identifications
\begin{equation}\label{equation-separatedhom}
H^iR\Gamma\mathcal Hom(P_F^7,P_G^3)
\simeq H^iR\Gamma\mathcal Hom(F,G),\qquad i=0,1,2.
\end{equation}
Compositions are represented by inserting the canonical inclusion $P_G^3\hookrightarrow P_G^7$. Equality of induced bundle maps is equality modulo a degree-minus-one boundary. An identity on $F$ is tested after precomposition with $P_{0,F}\twoheadrightarrow F$.
\end{lemma}

\paragraph{Proof outline.} Generate a positively twisted rank-$r$ bundle by $r+1$ sections, leaving a line kernel. Repeated two-section presentations keep every later rank equal to two. Different source and target lengths move the unwanted end terms outside the three degrees needed for maps, identities, and composition. The Serre-duality formula used for generation is \citet[Lemma~53.5.2, Tag~0BS6]{Stacks}.

\begin{proof}
The minimum slope of $E^+=E\otimes H$ is at least $2g+4$. Serre duality applied also to $E^+(-x)$ shows that $H^1(E^+)=0$ and that $E^+$ is globally generated. A general $(r+1)$-tuple of sections generates: for any fixed point, the non-surjective matrices have codimension two, and the incidence of a failure at some point of the curve has codimension at least one in the space of tuples. Properness makes its image closed.

The resulting kernel is a line $L^{-1}$, where $L=\det E^+$. Its degree satisfies
\[
r(2g+4)\leq\deg L\leq rh.
\]
Both $L$ and $L^{-1}H^{3r}$ are globally generated and have zero $H^1$. A generated line on a curve is generated by two general sections. Applying this successively gives maps from the terms \eqref{equation-fixedterms}; their line kernels alternate as
\[
K_{2v+1}=L^{-1}H^{-6vr},\qquad
K_{2v}=LH^{-6vr}\quad(v\geq1),
\]
with $K_1=L^{-1}$. At odd stages the generating line is $L^{-1}H^{3r}$, and at even stages it is $L$. This proves coverage. A prescribed presentation also lifts across a small Artinian coefficient extension whenever its bundle lifts: the obstruction to lifting each chosen generating map is the indicated vanishing $H^1$ tensored with the square-zero ideal. Surjectivity then follows from Nakayama's lemma.

Parameterize the differentials by their global sections and impose $d^2=0$. On the locus in question, a unit minor at a local ring splits off one rank-one map. Its adjacent product-zero relation and the next unit minor force and split the complementary rank-one summand. Continuing cancels all middle contractible pairs. Only free end modules remain, of ranks $r$ and one. This is an argument over local rings, so it works over nonreduced and nonnoetherian coefficient algebras and commutes with their base change. The rank conditions define an open parameter locus: the failure locus is closed on the proper curve over the parameter scheme, and its image is closed.

For a length-$a$ truncation there is a triangle
\[
T_F^a[a]\longrightarrow P_F^a\longrightarrow F
\longrightarrow T_F^a[a+1],
\]
where $T_F^a$ is its locally free end kernel. Derived global Hom between bundles on $X_R$, for an affine coefficient scheme $\Spec R$, has cohomology only in degrees zero and one: a two-affine cover computes it. The target-end error for length three therefore occupies degrees $[-3,-2]$. The source-end error against a target of length three, when the source has length seven, occupies $[4,8]$. Neither error changes Hom in degrees zero, one, or two, proving \eqref{equation-separatedhom}.

If $a:P_F^7\to P_G^3$ and $b:P_G^7\to P_J^3$ represent arrows, their product is $b\iota_Ga$, with $\iota_G:P_G^3\to P_G^7$ the inclusion. A degree-minus-one boundary expresses equality of their degree-zero classes exactly. For identities, use
\[
H^0R\Gamma\mathcal Hom(P_{0,F},P_F^3)=\Hom(P_{0,F},F).
\]
Since $P_{0,F}\to F$ is onto, equality after this precomposition is precisely equality of the bundle endomorphisms. The same test multiplied by a fixed Cartier section expresses a pole-cleared identity. All triangles have locally free end kernels, which is why the comparisons remain valid after arbitrary coefficient base change.
\end{proof}

\begin{remark}[Equal lengths do not give the required comparison]\label{remark-equal}
In the derived category, a partial resolution has the form $F\oplus T[a]$ on a curve, since the extension class lies in $\operatorname{Ext}^{a+1}(F,T)=0$ for $a\geq1$. With equal lengths, degree-zero Hom consequently contains $\Hom(T_F,T_G)$ as well as $\Hom(F,G)$. An endomorphism supported on the error term induces zero on the bundle but need not be a boundary. The source and target lengths in \eqref{equation-separatedhom}, and the top-generator test for the identity, prevent this extra condition from being imposed on bundle maps.
\end{remark}

\begin{lemma}[Finite transferred complexes with bounded degree]\label{lemma-transfer}
In the setting of Lemma~\ref{lemma-resolution}, let \(\mathcal D\) be a fixed finite diagram of bundle maps, their compositions and identities, allowing fixed external line twists, one-step absolute Frobenius pullback, and one pullback by a fixed automorphism preserving the chosen fixed terms. Suppose the external lines and all their fixed composites occurring in the diagram have absolute degree at most \(B\). The powers of \(H\) in the resolution terms \eqref{equation-fixedterms} are internal fixed terms, not external twists. The objects, arrows, inverses and equality witnesses have a polynomial presentation whose number of variables per phase is
\[
O_{p,\mathcal D}\bigl((1+g+\Delta+B)r^2\bigr),
\]
and whose equation degrees are bounded by a constant depending only on \(p\) and the fixed diagram. These statements hold over every coefficient algebra. Jet restriction adds \(O_{p,\mathcal D}(r^2\sum_xL_x)\) variables at lengths \(L_x\), without making the degree bound depend on \(L_x\). In particular the bound is \(O_p((1+g+\Delta)r^2)\) for a fixed diagram with \(B=O_p(1+g+\Delta)\).
\end{lemma}

\paragraph{The twist budget is necessary.}
For \(X=\mathbf P^1\), \(r=1\) and \(g=\Delta=0\), a single arrow \(\mathcal O_X\to\mathcal O_X(N)\) has an \((N+1)\)-dimensional affine space of choices; its nonzero scalar classes have dimension \(N\). A number of presentation variables independent of \(N\) is therefore impossible.

\paragraph{Proof outline.} Split the fixed \v Cech complexes once over $k$, and treat the variable differentials as a perturbation. The classical homological perturbation formulas of \citet{Brown1967} and \citet{Gugenheim1972}, as presented in \citet[\S\S2.1--2.4, Remark~2.3(iii), and \S3.2, pp.~1--4]{Crainic}, terminate because the internal degree has a fixed finite range. This controls polynomial degrees independently of \(r\), \(B\) and the coefficient-field degree. The Riemann--Roch estimate for the number of line-cohomology coordinates uses \citet[Lemma~53.5.2, Tag~0BS6]{Stacks}.

\begin{proof}
Choose two affine complements of points of $X$, with affine intersection, and compute every fixed line-bundle Hom block by its two-term \v Cech complex. Over the field $k$, split its cycles, boundaries and cohomology. On the direct sum of all blocks this gives fixed linear maps $i,\pi,h_0$ satisfying
\[
\pi i=1,\quad i\pi=1+\partial h_0+h_0\partial,
\quad h_0i=\pi h_0=h_0^2=0,
\]
where the finite cohomology space has zero differential and $\partial$ is the \v Cech differential. The sign of $h_0$ is chosen to match this displayed convention. These splittings are chosen once for the fixed line terms; none depends on a variable determinant or on a varying cohomology dimension.

The variable complex differentials give an additional differential $\delta$, and $(\partial+\delta)^2=0$ follows from the imposed $d^2=0$ equations. Each occurrence of $\delta$ increases internal degree, whereas $h_0$ preserves it. The internal range has bounded width, determined by lengths seven and three and the finite composition diagram. Thus, for one fixed integer $w$,
\[
Q=(1-\delta h_0)^{-1}\delta
  =\sum_{j=0}^{w}(\delta h_0)^j\delta
\]
is a finite sum. Define
\begin{equation}\label{equation-transfer}
\begin{aligned}
D&=\pi Qi,& i'&=i+h_0Qi,\\
\pi'&=\pi+\pi Qh_0,& h'&=h_0+h_0Qh_0.
\end{aligned}
\end{equation}
Since the initial data form a special deformation retract with a bounded filtration, the classical homological perturbation lemma \citep{Brown1967,Gugenheim1972}, in the formulation of \citet[\S\S2.1--2.4, Remark~2.3(iii), \S3.2, pp.~1--4]{Crainic}, gives
\[
D^2=0,\qquad (\partial+\delta)i'=i'D,\qquad
\pi'(\partial+\delta)=D\pi',\qquad \pi'i'=1,
\]
and \(i'\pi'=1+(\partial+\delta)h'+h'(\partial+\delta)\). The finite-series formulas are polynomial identities in the variable maps. They therefore give a contraction, and compute cycles and boundaries, after every coefficient-ring base change.

A degree-zero cycle in the finite complex represents a bundle map by Lemma~\ref{lemma-resolution}. To compose, apply the corresponding $i'$ maps, take the usual \v Cech cup composition with the inclusion of the short intermediate complex into the long one, and apply the target $\pi'$. This is a polynomial operation and induces the correct composition in cohomology. Equality is imposed by adjoining a vector in degree minus one and requiring its $D$-boundary to be the difference. The top-generator test uses the analogous finite complex with source $P_0$. Thus the inverse equations refer to actual bundles, rather than to an identity on an equal-length partial complex.

All these formulas use a bounded number of variable differential factors. A Frobenius pullback replaces each coefficient by its $p$-th power and each fixed line by its $p$-th power; it preserves the local split exactness just proved even if Frobenius on the coefficient ring is not flat. A fixed automorphism acts linearly on fixed cochain spaces. If a comparison of affine covers is needed, include that fixed comparison in the finite diagram; its width is still bounded. Consequently the degrees of the resulting polynomials are bounded independently of the dimensions of the coefficient spaces.

Here is the coordinate count. For a line $M$ of degree $d$ on $X$,
\begin{equation}\label{equation-linecoho}
h^0(M)+h^1(M)\leq |d|+2g+2.
\end{equation}
For \(d<0\) this follows from Riemann--Roch and \(h^0=0\); for \(d\geq0\) use \(h^0\leq d+1\) and Riemann--Roch. A top-to-top Hom block has multiplicity \(O(r^2)\) and line degree \(O_{p,\mathcal D}(B)\): both internal top terms are trivial. A block with exactly one positive-index term has multiplicity \(O(r)\) and degree \(O_{p,\mathcal D}(rh+B)\). A block with two positive-index terms has bounded multiplicity and the same degree bound. The external-composite hypothesis controls every line factor in these blocks, while Frobenius multiplies its degree by at most a fixed diagram-dependent power of \(p\). There are only a fixed number of blocks. Their total cohomology dimension is therefore
\[
 O_{p,\mathcal D}\bigl((h+g+B+1)r^2\bigr)
 =O_{p,\mathcal D}\bigl((1+g+\Delta+B)r^2\bigr).
\]
This includes differential parameters, Hom cycles and all boundary witnesses. Increasing \(B\) increases the dimensions of the fixed cohomology spaces, not the internal width of the finite perturbation series; hence it does not increase the polynomial degree bound.

We detail jet restriction to make the coefficient-ring assertion explicit. Choose the two omitted points outside the finite jet support. Restriction from the first affine in the \v Cech cover and zero on positive \v Cech degree is a chain map to the one-affine jet complex. After the polynomial comparison $i'$, an arrow therefore becomes an actual chain map of the restricted partial resolutions. Its top component induces the required quotient map.

On a jet ring $R[t]/(t^L)$ write the local presentation as $P_1\xrightarrow{d_1}P_0\to E\to0$, incorporating the fixed twist of $H$. A frame and a lift of its inverse are expressed by matrices $u,v,w$ satisfying
\begin{equation}\label{equation-frames}
ud_1=0,\qquad uv=1,\qquad vu-1=d_1w.
\end{equation}
These equations say exactly that the quotient is identified with $(R[t]/(t^L))^r$. Conversely, a frame lifts to such $v,w$ because the quotient, $P_0$, and the middle kernels are projective there. If $a^0$ is the top component of a restricted arrow, its framed matrix is $u_{\rm target}a^0v_{\rm source}$; for Frobenius use $F(v_{\rm source})$. The entries are polynomials in the existing variables and the frame variables. Every matrix has side lengths $O(r)$, and truncation adds $O(r^2L)$ coefficients. Coefficient multiplication modulo $t^L$ is bilinear, while Frobenius has degree $p$. Hence increasing $L$ increases only the number of coefficients, not the polynomial degree. The local splitting of the end kernels also shows that restriction introduces no unaccounted Tor terms.
\end{proof}

\begin{proposition}[A family for complete linear local types]\label{proposition-atlas}
With the data of the linear part of Theorem~\ref{theorem-linear}, put
\[
A_0=1+g+|P|+\sum_xd_x.
\]
There are constants $C_p,D_p$ depending only on $p$ and an open subscheme $S$ of an affine zero scheme in at most $C_pfA_0r^2$ variables, with equations of degree at most $D_p$, such that every $k$-point gives a representation with the prescribed local types and every such representation is represented. The families of bundles, Frobenius maps and exact integral local comparisons are defined over arbitrary coefficient algebras.
\end{proposition}

\paragraph{Proof outline.} Encode each one-step Frobenius map through the separated resolutions, then impose local comparison only to the finite precision justified by Lemma~\ref{lemma-jets}. Keeping the one-step phases separate prevents the polynomial degree from growing with $q$.

\begin{proof}
Use $c_x=\lceil pd_x\rceil$ and the divisor $Z$ of Lemma~\ref{lemma-slopes}; then
\[
\Delta\leq p\sum_xd_x+|P|,\qquad 1+g+|P|+\Delta=O_p(A_0).
\]
Choose the terms of Lemma~\ref{lemma-resolution} and write \(Q_j=E_j\otimes H\) for their quotients. In these coordinates the two arrows \eqref{equation-arrows} are
\[
 F_X^*Q_j\longrightarrow Q_{j+1}\otimes H^{p-1},\qquad
 Q_{j+1}\longrightarrow F_X^*Q_j\otimes H^{1-p}(Z).
\]
Their product twists are \(\mathcal O_X(Z)\), and the identity twists are trivial. Thus all external lines and fixed composites have absolute degree at most
\[
 B_0=(p-1)h+\Delta=O_p(1+g+\Delta).
\]
For each of the \(f\) coefficient phases, Lemma~\ref{lemma-transfer} gives the \(O_p(A_0r^2)\) coordinate bound and parameterizes both arrows with their products equal to the fixed Cartier inclusions. This is a fixed-size diagram per phase. No equation obtained by expanding an entire $q$-Frobenius composite is used. The open unit-minor conditions produce genuine bundles. The two product identities make the forward arrows isomorphisms on $U$, with inverse poles at most $Z$.

For every $x$ set
\[
N_x=\left\lfloor\frac{c_x}{p-1}\right\rfloor+1,
\qquad L_x=N_x+c_x.
\]
Thus $(p-1)N_x>c_x$ and $\sum_xL_x=O_p(\Delta+|P|)$. Choose bases in the canonical local lattices of the prescribed representations and their $f$ coefficient twists. Their Frobenius matrices are fixed power series $V_{x,j}$ with inverse poles at most $c_x$. Only their first $L_x$ coefficients occur. Use \eqref{equation-frames} to frame the variable quotients on these jets, and impose \eqref{equation-jetequation} with the fixed reference matrices. Lemma~\ref{lemma-jets} upgrades these equations to exact integral local comparisons over every coefficient algebra. It is the complete local representation, including its matrices, that enters as fixed coefficients; the numerical estimate uses only the uniform inverse-pole bound.

Composing the cyclic arrows gives \(F_q^*E_0\simeq E_0\) on \(U\). Katz's correspondence identifies such objects with finite \'etale \(\FF_q\)-local systems \citep[Proposition~4.1.1, pp.~142--145]{KatzFrobenius}. Its characteristic-\(p\) fixed-frame proof applies over arbitrary coefficient algebras: locally the fixed-vector equations are \(v^{[q]}=Av\), with \(A\) invertible. They define a finite free algebra of rank \(q^r\), with basis the monomials having every exponent less than \(q\), and Jacobian \(-A\). On an algebraically closed fibre the solutions form an \(r\)-dimensional \(\FF_q\)-space and span the bundle: subtracting the Frobenius transform of a shortest normalized dependence forces its coefficients into \(\FF_q\). The fixed-frame scheme is therefore an \'etale surjection and a \(\GL_r(\FF_q)\)-torsor, hence finite \'etale. Extension of scalars recovers the unit bundle and its morphisms. The integral comparisons give exactly the prescribed local representations.

Conversely the canonical bundles of any representation being counted satisfy the slope bounds and have the fixed local lattices. Lemma~\ref{lemma-resolution} supplies presentations, Lemma~\ref{lemma-transfer} supplies map and identity witnesses, and the local frames give a point of $S$. The object and map coordinates use $O_p(fA_0r^2)$ variables, and the jets add $O_p(fr^2\sum_xL_x)$, within the same bound. All equations have degree bounded solely in terms of $p$. This proves the proposition.
\end{proof}

\section{Open isomorphism classes and the component count}\label{section-count}

\begin{lemma}[The represented classes are open]\label{lemma-open}
In the family of Proposition~\ref{proposition-atlas}, the points representing any fixed representation class form the image of an \'etale morphism of finite presentation to $S$. Distinct classes give disjoint nonempty open subsets of $S$.
\end{lemma}

\paragraph{Proof outline.} Nilpotent invariance lifts an isomorphism uniquely on the open curve. The fixed local models extend it across the boundary, so the proper Isom functor is formally \'etale and its image is open.

\begin{proof}
Fix the corresponding proper-curve unit object \(E^0_\bullet\). Proper Hom is affine of finite presentation \citep[Proposition~99.3.10, Tag~08K6]{Stacks}. Adjoining inverse maps and imposing inverse and cyclic unit equations gives its Isom functor with the universal family; Frobenius on map coefficients is polynomial of degree \(p\).

Let \(R'\to R\) be a small Artinian extension and fix an isomorphism over \(R\). Nilpotent invariance lifts it uniquely on \(U_{R'}\) as an isomorphism of finite \'etale local systems \citep[Lemma~58.8.3, Tag~0BQB]{Stacks}. We must extend both bundle maps integrally at the boundary.

At each completed disc, the retained jets identify both objects over $R'$ with their fixed canonical local models, compatibly with reduction to $R$. Under those identifications, the given reduced isomorphism is an automorphism of the fixed local finite $\FF_q$-system. By full faithfulness of nilpotent invariance it is the unique lift of its residue-field automorphism. This automorphism preserves the canonical invariant lattice, by the functoriality in Lemma~\ref{lemma-lattice}. Its constant lift over $R'$ therefore gives an integral local isomorphism. The global lift on the punctured curve restricts to this one, again by full faithfulness of finite \'etale invariance. It and its inverse consequently have no boundary poles.

Faithful flatness of the local completions descends membership in the integral Hom modules, extending both maps over \(X_{R'}\). Their inverse and cyclic identities extend because these Hom bundles have no Cartier-divisor torsion. This proves unique lifting at every specified Artinian point. The infinitesimal criterion makes the finite-presentation Isom morphism \'etale at closed points \citep[Tags~02HT, 02HM, 00UR]{Stacks}, hence everywhere: the complement of the \'etale locus, if nonempty, would contain a closed point. Its image is open.

Any isomorphism of the represented representations on $U$ preserves their canonical completed lattices by the same local functoriality. It is consequently an isomorphism of the proper-curve objects. Thus the image is exactly the represented class on geometric points. Distinct images cannot intersect: an intersection of two nonempty open images would contain a $k$-point, giving an isomorphism of the two classes. Equivalently, any isomorphism after an algebraically closed coefficient extension gives a point of a finite-type Isom scheme and hence a $k$-point.
\end{proof}

\begin{lemma}[Ordinary affine component bound]\label{lemma-bezout}
If a closed subscheme $T\subset\mathbf A^m_k$ is defined by polynomials of degree at most $D\geq1$, then
\[
\#\Irr(T)\leq(m+1)D^m.
\]
The bound also holds for an open part of $T$, and bounds the number of disjoint nonempty open subsets in any partition of that open part.
\end{lemma}

\begin{proof}
Fix a dimension $d$. At the generic prime of every $d$-dimensional irreducible component, the localized defining ideal is primary for the maximal ideal of a regular local ring of dimension $m-d$. Choose $m-d$ constant linear combinations of the defining polynomials which form a system of parameters simultaneously at these finitely many primes. Successive prime avoidance permits this over the infinite field $k$. Each selected component is then a component of the zero locus of the chosen equations.

Intersect with $d$ general affine hyperplanes. Their projective closures meet every selected component in a nonempty finite set, avoiding both its boundary at infinity and its intersections with the other components, which have smaller dimension within it. The selected points are therefore isolated in the full intersection even when the chosen equations also have larger-dimensional components. The resulting square system has $m$ equations of degrees at most $D$. The ordinary isolated-intersection B\'ezout bound gives at most $D^m$ isolated points \citep[Corollary~VIII.3]{Mondal}. Hence there are at most $D^m$ components of dimension $d$. Summing over $0\leq d\leq m$ gives the assertion. Passing to an open subset cannot split an irreducible component, and two disjoint nonempty opens cannot meet the same irreducible component.
\end{proof}

\begin{proof}[Proof of the linear assertion of Theorem~\ref{theorem-linear}]
Apply Proposition~\ref{proposition-atlas} and Lemma~\ref{lemma-open}. Every class is represented by a nonempty open subset of $S$, and these opens are disjoint. With $m\leq C_pfA_0r^2$, Lemma~\ref{lemma-bezout} gives
\[
\#\{\text{classes}\}\leq(m+1)\max\{2,D_p\}^m
\leq p^{C'_pfA_0r^2}=q^{C'_pA_0r^2}.
\]
The prefactor is absorbed since $f,A_0,r\geq1$. This is \eqref{equation-mainlinear}.
\end{proof}

\section{Scalar cohomology and projective lifting}\label{section-scalars}

\begin{lemma}[Cyclic coefficients with their actual action]\label{lemma-twistedh2}
Let $W$ be a smooth connected affine curve over an algebraically closed field of characteristic $p$. If $\mathcal M$ is a finite locally constant sheaf of cyclic groups of order prime to $p$, with fibre $M$ and its actual $\pi_1(W)$-action, then
\[
H^2_{\et}(W,\mathcal M)=0,
\qquad H^2_{\rm cont}(\pi_1(W),M)=0.
\]
In particular, every projective or projective field-semilinear representation on $W$ lifts to its general linear counterpart over the same finite field and with the same field character.
\end{lemma}

\begin{proof}
Filter the cyclic fibre by its primary parts and their powers. Each successive quotient is a rank-one \(\FF_\ell\)-local system, with \(\ell\ne p\), trivialized by a Galois cover \(W'\to W\) whose group lies in \(\FF_\ell^\times\). Averaging kills its positive group cohomology. Cartan--Leray \citep[Theorem~14.9]{Milne} therefore identifies its degree-two cohomology with invariants in \(H^2_{\et}(W',\FF_\ell)=0\) \citep[Lemma~59.69.3, Tag~03RR]{Stacks}. The filtration gives \(H^2_{\et}(W,\mathcal M)=0\).

Every degree-one class on the tower of finite Galois covers trivializing \(\mathcal M\) dies on a further cover: trivialize its finite torsor and take a Galois closure. The tower Cartan--Leray sequence thus gives
\[
H^2_{\rm cont}(\pi_1(W),M)\hookrightarrow H^2_{\et}(W,\mathcal M)=0
\]
with the actual action on \(M\) \citep[Theorem~14.9 and Remark~14.10]{Milne}.

For field character \(\chi\), the kernel of
\(\GL_r(\FF_q)\rtimes\Gamma_q\to\PGL_r(\FF_q)\rtimes\Gamma_q\)
is \(\FF_q^\times(\chi)\). Set-theoretic lifts on the finite image give a continuous two-cocycle in this module; its vanishing class lets a continuous one-cochain adjust the lifts to a homomorphism without changing the field projection. The ordinary case has trivial scalar action.
\end{proof}

\begin{lemma}[The local twisted scalar group]\label{lemma-localh1}
Let $K=k((t))$ and let $\chi:G_K\to\Gamma_q$ have image order $a\mid f$. Set $q_0=p^{f/a}$ and $M_\chi=\FF_q^\times(\chi)$. Then
\begin{equation}\label{equation-localh1}
|H^1(G_K,M_\chi)|=q_0-1\leq q-1.
\end{equation}
For a fixed local projective-semilinear map, its linear-semilinear lifts, if nonempty, have at most $q_0-1$ classes under linear conjugation. The assertion remains valid when $p\mid a$.
\end{lemma}

\begin{proof}
Let $K'/K$ be the cyclic extension defined by $\chi$, of group $C_a$. It has residue field $k$, so $K'=k((s))$ after choosing a uniformizer. Put $n=q-1=q_0^a-1$ and identify the scalar group additively with $\mathbf Z/n$. A generator of $C_a$ acts by multiplication by $q_0$. The two maps in the cyclic resolution \citep[Chapter~II, Example~1.20, p.~66, and Proposition~3.4, p.~81]{MilneCFT} are multiplication by
\[
q_0-1\quad\hbox{and}\quad T=1+q_0+\cdots+q_0^{a-1}=\frac{n}{q_0-1}.
\]
The invariants and the image of $T$ both have order $q_0-1$, and the kernel of $T$ and the image of $q_0-1$ both have order $T$. Their evident containments are equalities. Thus $H^1(C_a,M)=H^2(C_a,M)=0$, without division by $a$.

Inflation--restriction consequently gives
\[
H^1(G_K,M_\chi)=H^1(G_{K'},M)^{C_a}.
\]
Kummer theory \citep[\S59.28, Lemma~59.28.1, Tag~03PK]{Stacks} and valuation identify $H^1(G_{K'},M)$ with $K'^\times/K'^{\times n}=\mathbf Z/n$: every unit has an $n$-th root because $k$ is algebraically closed and $n$ is invertible. Geometric deck pullback preserves valuation and acts trivially on this cyclic quotient. The coefficient action still multiplies it by $q_0$, so its invariant subgroup has order $q_0-1$. This proves \eqref{equation-localh1}.

After fixing one lift of a fixed projective map, all other lifts differ from it by a continuous crossed character with values in $M_\chi$. Scalar conjugation identifies coboundaries, and further linear conjugation can only identify more classes. For a local projective class under linear conjugation, lift the conjugating projective matrix first. This proves the assertion about lifts.
\end{proof}

\begin{lemma}[The different after a scalar lift]\label{lemma-scalardifferent}
If a local projective, or projective-semilinear, map has splitting field $L/K$ of normalized different at most $d$, a linear lift has splitting field $\widetilde L$ satisfying
\[
\frac{\delta(\widetilde L/K)}{e(\widetilde L/K)}\leq d+1.
\]
More precisely, if $e=e(L/K)$ and $b=e(\widetilde L/L)$, the added term is $(b-1)/(eb)$.
\end{lemma}

\begin{proof}
The relative group of $\widetilde L/L$ is a subgroup of $\FF_q^\times$, so the extension is tame. It has different exponent $b-1$. Transitivity of the different gives
\[
\delta(\widetilde L/K)=b\,\delta(L/K)+(b-1).
\]
Divide by $eb$. In these equal-characteristic complete discrete valuation fields transitivity can also be read directly from the derivative formula for the different: if $t=F(s)$ and $s=G(w)$, then $(F\circ G)'=F'(G)G'$, with valuations giving the asserted sum. The derivative formula is \citet[\S49.12, especially Example~49.12.5, Tag~0BWB]{Stacks}.
\end{proof}

\begin{proof}[Proof of the projective assertion of Theorem~\ref{theorem-linear}]
If the fibre is nonempty, Lemma~\ref{lemma-twistedh2} supplies one global linear lift and hence one local lift at every point. Every other linear lift of a fixed local projective map differs by a scalar character. Lemma~\ref{lemma-localh1} with $a=1$ gives at most $q-1$ possibilities per point. Lemma~\ref{lemma-scalardifferent} bounds their normalized differents by $d_x+1$. Apply the linear theorem to each of at most $(q-1)^{|P|}$ tuples of local lifts and use the surjection from linear classes to projective classes. Both the added $|P|$ in the different sum and the factor $(q-1)^{|P|}$ are absorbed in \eqref{equation-mainlinear}. If the fibre is empty there is nothing to count.
\end{proof}

\begin{corollary}[Allowing several local types]\label{corollary-localchoices}
If the allowed local linear or projective types at $x$ number at most $q^{b_xr^2}$ and all have normalized different at most $d_x$, the corresponding global classes number at most
\[
q^{\{c_p(1+g+|P|+\sum_xd_x)+\sum_xb_x\}r^2}.
\]
\end{corollary}

\begin{proof}
Sum Theorem~\ref{theorem-linear} over the allowed tuples.
\end{proof}

\section{Semilinear descent and the cancellation of the field degree}\label{section-semilinear}

\begin{lemma}[The exact skew Frobenius model]\label{lemma-skew}
Let $W$ be a connected locally noetherian scheme over $\FF_q$ and let $\chi:\pi_1(W)\twoheadrightarrow\langle\sigma\rangle$ have image order $a$, where $\sigma(z)=z^{q_0}$ and $q_0=p^\nu$ with $f=a\nu$. Let $v:V\to W$ be its cyclic finite \'etale cover. Choose the deck generator $\tau$ so that pullback descent $\tau^*\mathcal L\to\mathcal L$ has scalar action $\sigma$. Then rank-$r$ linear-semilinear representations with field character $\chi$, modulo linear conjugation, are equivalent to vector bundles $E$ on $V$ with
\begin{equation}\label{equation-skewmap}
\Phi:\tau^*F_{q_0}^*E\xrightarrow{\sim}E.
\end{equation}
Morphisms commute with $\Phi$. The construction works over arbitrary coefficient-base extensions, with finite local systems in place of base-point notation.
\end{lemma}

\begin{proof}
Put $T=\tau^*F_{q_0}^*$. Absolute Frobenius commutes with pullback, and $\tau^a=1$, so $T^a=F_q^*$. Define
\[
\Psi=\Phi\circ T\Phi\circ\cdots\circ T^{a-1}\Phi:F_q^*E\xrightarrow{\sim}E.
\]
Its fixed vectors give the finite \'etale $\FF_q$-local system $\mathcal L$ of Proposition~\ref{proposition-atlas}. Rotating the factors gives
\[
\Psi\circ T^a\Phi=\Phi\circ T\Psi.
\]
Thus $\Phi$ sends the appropriate Frobenius-pulled fixed vectors to fixed vectors and gives a $\sigma$-semilinear map $D:\tau^*\mathcal L\to\mathcal L$. Its $a$-fold deck composite is the action of $\Psi$ on its fixed vectors, hence the identity. This is a genuine descent datum on the finite locally constant sheaf. Effective finite \'etale descent \citep[Lemma~95.6.1, Tag~0BLY]{Stacks} gives a local system on $W$ with exactly the prescribed field character.

Conversely, restrict a linear-semilinear local system to $V$. It becomes an $\FF_q$-linear system $\mathcal L$ with this semilinear deck descent. Set $E=\OO_V\otimes_{\FF_q}\mathcal L$. The scalar rule $D(cv)=c^{q_0}D(v)$ is precisely the rule needed for the linear map \eqref{equation-skewmap} out of $\tau^*F_{q_0}^*E$. Its $a$-fold composite is the ordinary $q$-unit map. Fixed frames recover the objects, morphisms and descent data in both directions. All constructions commute with coefficient base change.

No element of $\pi_1(W)$ lifting the deck generator has been chosen. In general its $a$-th power lies in $\pi_1(V)$ and need not be the identity; the resulting path transport is included in descent. Imposing an additional order-$a$ matrix identity would change the category.
\end{proof}

\paragraph{Proof outline.} Passing to the field-character cover multiplies geometric complexity by its degree $a$, but the skew description needs only $f/a$ Frobenius phases. The two costs cancel in the exponent. The local scalar calculation then passes from linear to projective semilinear representations. The geometric complexity bound uses wild Riemann--Hurwitz in \citet[Lemma~53.12.2 and its preceding different-divisor derivation, Tag~0C1B]{Stacks}.

\begin{proof}[Proof of Theorem~\ref{theorem-semilinear}]
First fix local conjugacy under the linear subgroup. By Lemma~\ref{lemma-twistedh2}, every global projective-semilinear representation lifts over the same field and with the same $\chi$. Lemma~\ref{lemma-localh1} shows that at most $(q-1)^{|P|}$ tuples of full linear-semilinear local types arise after choosing one lift tuple. We bound each tuple separately.

Write $a=|\im\chi|$, $\nu=f/a$, $q_0=p^\nu$, and
\[
A_0=1+g+|P|+\sum_xd_x.
\]
Let $V^\circ\to U$ be the actual connected field-kernel cover and $V$ its smooth projective completion. Its boundary is $P_V$. At $x$, the local field-character extension $K'_x/K_x$ has degree $a_x$, different exponent $\delta'_x$, and $a/a_x$ branches in $P_V$. Since this extension is a quotient of the given full local splitting extension,
\[
0\leq\delta'_x\leq a_xd_x.
\]
Riemann--Hurwitz, with the wild differents included, gives
\begin{equation}\label{equation-fieldgenus}
\begin{split}
2g(V)-2&=a(2g-2)+\sum_x(a/a_x)\delta'_x,\\
|P_V|&=\sum_xa/a_x\leq a|P|,\\
1+g(V)+|P_V|&=O(aA_0).
\end{split}
\end{equation}

Let $L_x/K_x$ split the fixed projective-semilinear type. Since $K'_x\subset L_x$, transitivity of the different gives
\[
\frac{\delta(L_x/K'_x)}{e(L_x/K'_x)}
=a_x\frac{\delta(L_x/K_x)}{e(L_x/K_x)}-\delta'_x
\leq a_xd_x-\delta'_x.
\]
Over $L_x$, a linear lift adds a tame scalar extension. Applying Lemma~\ref{lemma-scalardifferent} over $K'_x$ bounds the normalized different of the restricted linear type at $y\mid x$ by
\[
d'_y=a_xd_x-\delta'_x+1.
\]
This is nonnegative, constant along each deck orbit, and satisfies
\[
\sum_{y\in P_V}d'_y\leq a\sum_{x\in P}(d_x+1).
\]
Put $c_y=\lceil pd'_y\rceil$, $Z_V=\sum_yc_yy$, and $\Delta_V=\deg Z_V=O_p(aA_0)$. This divisor is deck invariant. Notice that the estimate sums the local costs; it does not multiply a worst local depth by every branch.

The canonical lattices of the restricted linear system, together with its semilinear deck comparison, give only $\nu$ independent coefficient phases $E_0,\ldots,E_{\nu-1}$ on $V$. With the convention of Lemma~\ref{lemma-skew}, set $E_\nu=\tau^{-1*}E_0$. There are arrows
\begin{equation}\label{equation-skewarrows}
F_V^*E_j\longrightarrow E_{j+1},\qquad
E_{j+1}(-Z_V)\longrightarrow F_V^*E_j,
\quad 0\leq j<\nu,
\end{equation}
with the Cartier inverse identities. To construct their extensions, one may normalize in a cover trivializing the full linear-semilinear representation and take invariants under its linear kernel. Intertwiners from coefficient and deck actions preserve these integral invariants, so the last comparison extends over every boundary point. Thus \eqref{equation-skewarrows} includes the actual semilinear data, not just the linear restriction on $V^\circ$.

The slope proof of Lemma~\ref{lemma-slopes} works around this skew cycle because $\tau$ preserves slopes. Hence all slopes lie in $[-\Delta_V/(p-1),0]$. Choose a line $H_0$ on $X$ of degree $\lceil C_pA_0\rceil$, for one sufficiently large constant $C_p$, and put $H=v^*H_0$ on $V$. By \eqref{equation-fieldgenus} one can choose $C_p$ so that
\[
\deg H=O_p(aA_0),\qquad
\deg H-\Delta_V/(p-1)\geq2g(V)+4.
\]
This $H$ has its canonical deck linearization. Use the fixed terms $P_0=\OO_V^{r+1}$ and $P_i=(H^{-3ir})^{\oplus2}$ for $1\leq i\leq7$. They are deck invariant. There are $\nu$ independent complexes; the terminal one is the actual $\tau^{-1}$-pullback of the first, not a new variable complex.

The fixed-resolution construction of Lemma~\ref{lemma-resolution} applies to this \(H\): its proof needs only the displayed lower bound on \(\deg H\). After twisting the quotients by \(H\), the external lines are \(H^{p-1}\), \(H^{1-p}(Z_V)\), their product \(\mathcal O_V(Z_V)\), and the trivial line. Deck pullback preserves these lines with their fixed linearizations. Their absolute degrees are bounded by
\[
 B_V=(p-1)\deg H+\Delta_V=O_p(aA_0).
\]
The construction and three-block estimate of Lemma~\ref{lemma-transfer}, with this actual \(\deg H\) and twist budget, express the maps and both inverse products in \eqref{equation-skewarrows} by polynomial equations over every coefficient algebra. For the cochains take pullbacks of two affine complements on $X$; they are affine on $V$, have affine intersection, and are deck invariant. Deck pullback is consequently an actual fixed linear operation on the chosen cochains. Transfer need not use a deck-invariant splitting: its inclusion and projection maps already compute this additional fixed operation with the same bounded internal width. No averaging by the degree $a$ is required.

In \eqref{equation-linecoho} the genus and all relevant line degrees are now $O_p(aA_0)$ at the top and $O_p(aA_0r)$ in a mixed block. The same three-block calculation therefore gives $O_p(aA_0r^2)$ coordinates per phase. One-step Frobenius still has degree $p$, and the last fixed deck pullback does not change the degree bound.

For the local conditions, put
\[
N_y=\left\lfloor\frac{c_y}{p-1}\right\rfloor+1,
\qquad L_y=N_y+c_y,
\qquad\sum_yL_y=O_p(aA_0).
\]
The fixed full local semilinear type supplies the reference lattices on every branch over $x$, their coefficient phases, and their deck permutation. Frame the variable quotients by \eqref{equation-frames} and impose the jet comparisons with these reference models, using the actual $\tau^{-1}$-pullback at the last arrow. Substitution by the fixed disc automorphism is linear on the truncated coefficient spaces, including for wild deck action. Lemma~\ref{lemma-jets}, on the product of discs and phases, makes these comparisons exact: transport improves order $j$ to at least $pj-c_y$, and deck pullback preserves that order and the chosen lengths. Thus these equations fix the full local skew object, not merely its linear restriction.

The composite of the $\nu$ arrows on $V^\circ$ is $F_{q_0}^*E_0\simeq\tau^{-1*}E_0$; its $\tau$-pullback is \eqref{equation-skewmap}. Lemma~\ref{lemma-skew} recovers exactly the local system on $U$. Its $q$-unit map is obtained by composition for effectivity; this long composite is not expanded in the polynomial equations. Conversely every representation in the chosen lift tuple gives its canonical phases and is covered.

The openness proof also retains the skew data. A specified Artinian isomorphism lifts uniquely on $U$ as an isomorphism of finite local systems. Pull it to $V^\circ$. The fixed local skew models and functorial invariant lattices extend it over each completed disc, and faithful flatness extends it over $V$. The deck identity holds on the dense complement and hence everywhere. The proper Isom functor with the skew equations is of finite presentation and \'etale by the same specified-point argument as Lemma~\ref{lemma-open}. Its distinct classes therefore have disjoint open images.

The total coordinate cost is
\begin{equation}\label{equation-cancellation}
O_p(\nu aA_0r^2)=O_p(fA_0r^2),
\end{equation}
and the equation degree is bounded only in terms of $p$. Lemma~\ref{lemma-bezout} yields $q^{C_pA_0r^2}$ classes for each lift tuple. Multiplication by $(q-1)^{|P|}$ proves the assertion for local conjugation in the linear subgroup. If a local class was prescribed under the full semilinear group, it splits into at most $[\PGL_r(\FF_q)\rtimes\Gamma_q:\PGL_r(\FF_q)]=f$ linear-subgroup classes, with unchanged splitting fields. The factor $f^{|P|}\leq q^{|P|}$ is absorbed in the constant. This completes the proof.
\end{proof}

\section{Covers with prescribed completed local algebras}\label{section-covers}

We prove Theorem~\ref{theorem-covers}. The local data will be lifted once and then used for every member of the fibre. The proof requires neither a simultaneous Galois lift of the local extensions nor a reduced discriminant.

\begin{lemma}[The characteristic-zero discriminant count]\label{lemma-charzero}
Let $E$ be a smooth projective connected genus-$h$ curve over an algebraically closed field of characteristic zero, and fix an effective divisor $\Delta$ of degree $D$ on $E$. The number of degree-$n$ finite generically \'etale covers with smooth source and discriminant $\Delta$, including disconnected sources, is at most $(n!)^{2h}n^{2D}$.
\end{lemma}

\begin{proof}
Write the support as $b_1,\ldots,b_s$, with multiplicities $d_j$. The fundamental group of the complement has generators
\[
x_1,y_1,\ldots,x_h,y_h,\sigma_1,\ldots,\sigma_s,
\qquad \prod_i[x_i,y_i]\prod_j\sigma_j=1,
\]
where $\sigma_j$ generates the corresponding inertia group \citep[Expos\'e~XIII, Corollary~2.12 and its characteristic-zero proof]{SGA1}. This statement over arbitrary algebraically closed characteristic-zero fields follows by change of algebraically closed field from a finitely generated field of definition and Riemann existence; no embedding of the whole ground field into $\mathbf C$ is needed.

Label a geometric fibre of the cover, giving a homomorphism to $S_n$. If the inertia permutation at $b_j$ has cycle lengths $e_1,\ldots,e_v$, its discriminant multiplicity is
\[
d_j=\sum_{i=1}^v(e_i-1)=n-v.
\]
Decomposing each cycle into transpositions expresses that permutation as a product of exactly $d_j$ transpositions. There are at most $\binom n2^{d_j}\leq n^{2d_j}$ such products. The $2h$ handle generators have at most $(n!)^{2h}$ images. Discarding the relation and any transitivity requirement gives the bound. Passing from labelled representations to isomorphism classes can only decrease it. A finite cover with smooth source is the normalization in its generic finite algebra, so its restriction to the complement determines it. For $n=1$ the assertion is immediate.
\end{proof}

\begin{proposition}[Limits of prescribed-discriminant lifting]\label{proposition-discriminant-correction}
Let $k$ be algebraically closed of characteristic two and $W=W(k)$. The tame extension $k[[t]]\to k[[s]]$, $t\mapsto s^3$, has no finite flat lift over any finite extension of complete discrete valuation rings $W\subset R$ whose discriminant ideal is $(t^2+2t)\subset R[[t]]$.

More precisely, for $b_0,b_1\in2W$, the divisor defined by $t^2+b_1t+b_0$ is the discriminant of such a lift after a finite extension if and only if
\[
b_1\in4W,\qquad b_0-b_1^2/4\in8W.
\]
In general residue characteristic $p$, the finite-flat discriminant-map assertion of \citet[Lemma~4.4]{deJongKatz} holds for a tame factor of degree $e<p$. Their prescribed-discriminant lifting assertion in Lemma~4.5 holds for products when every factor degree is less than $p$.
\end{proposition}

\paragraph{Proof outline.} The local assertions being tested are \citet[Lemmas~4.4--4.5, pp.~6--7]{deJongKatz}. A tame cubic deformation has a two-parameter normal form. Its trace discriminant imposes a divisibility condition which an arbitrary lift of the special discriminant need not satisfy. For the positive statement, the bound on each factor degree prevents wild ramification anywhere in the deformation, restoring the zero-dimensional discriminant fibre required by the source argument.
\begin{proof}
Any finite flat lift $A_R$ of the given algebra is isomorphic to $R[[s]]$ as a complete $R$-algebra. Choose a lift of the special parameter. The resulting map $R[[s]]\to A_R$ is an isomorphism modulo the uniformizer $\pi$; flatness and successive lifting show that it is an isomorphism modulo every $\pi^m$, and completeness gives the assertion. Thus its structure map is $t\mapsto f(s)$ with $f(s)\equiv s^3\pmod\pi$.

This power series can be put in the form
\[
f(s)=s^3+a_1s+a_0,\qquad a_0,a_1\in\mathfrak m_R,
\]
by an $R$-automorphism of the source reducing to the identity. To see this without assuming a polynomial equation, suppose the form has been achieved modulo $\pi^m$. Write the remaining error as $\pi^m g(s)$ and decompose $g(s)\bmod\pi$ as $c_0+c_1s+s^2h(s)$. A substitution $s\mapsto s+\pi^m u(s)$ changes that error by $3s^2u(s)$ modulo $\pi$, since $f'(s)\equiv3s^2$ and $3$ is a unit. Choose $u$ to cancel the last summand and absorb $\pi^m c_0,\pi^m c_1$ into $a_0,a_1$. The successive substitutions converge $\pi$-adically and give the claimed normal form.

In the basis $1,s,s^2$, the determinant of the trace pairing is
\[
-4a_1^3-27(a_0-t)^2.
\]
Its monic distinguished generator is therefore
\begin{equation}\label{equation-cubic-discriminant}
(t-a_0)^2+\frac{4a_1^3}{27}.
\end{equation}
Modulo two this is $t^2+a_0^2$, independent of $a_1$. Hence the closed fibre of the discriminant map on the two formal parameter spaces has ring $k[[a_0,a_1]]/(a_0^2)$ and is not finite over $k$. This disproves the finite-flat assertion of the cited Lemma~4.4 under its original tame-only hypothesis.

Equality of discriminant ideals is equality of their monic distinguished generators. The choice $t^2+2t$ would force $-2a_0=2$, hence $a_0=-1$, contradicting $a_0\in\mathfrak m_R$. This remains impossible after every finite extension of $W$, so it also disproves the cited Lemma~4.5, even for a generically reduced prescribed divisor.

For the exact criterion, normalize the valuation by $v(2)=1$. Coefficient comparison in \eqref{equation-cubic-discriminant} forces
\[
a_0=-b_1/2,\qquad a_1^3=27(b_0-b_1^2/4)/4.
\]
The first parameter has positive valuation precisely when $b_1\in4W$. The second equation has a root of positive valuation after a finite extension precisely when $b_0-b_1^2/4\in8W$, including the case that it is zero. These conditions are necessary and sufficient, proving the cubic assertion.

For the positive general assertion, a tame factor of degree $e$ has the analogous normal form $s^e+a_{e-2}s^{e-2}+\cdots+a_0$. The source and discriminant deformation spaces have regular complete local rings
\[
W[[a_0,\ldots,a_{e-2}]],\qquad W[[b_0,\ldots,b_{e-2}]],
\]
and the discriminant morphism induces the ring map from the second ring to the first. Its coefficients are polynomial in the $a_i$. Assume $p>e$. If its special discriminant is $t^{e-1}$, every finite critical value of the degree-$e$ polynomial is zero. All ramification indices are at most $e<p$, so their different exponents are $e_i-1$. The discriminant exponent $e-1$ over zero is thus $e$ minus the number of roots over zero, forcing a single root. The polynomial is $(s-c)^e$; its missing $s^{e-1}$ coefficient and invertibility of $e$ force $c=0$. Consequently the special discriminant fibre is supported at the origin and has finite length. Complete Nakayama gives a finite ring map. The target parameters, together with $p$, form a system of parameters in the regular source ring; they are a regular sequence, so the finite module is flat. This proves the corrected finite-flat assertion. Degree one is the trivial zero-parameter case.

For a product of factors, write the prescribed distinguished discriminant polynomial as a product of monic polynomials of degrees $e_i-1$ after a finite extension of the DVR. This is possible by adjoining its roots, all of which have positive valuation. Pulling back each finite flat discriminant map gives a nonzero finite flat algebra; a generic point, followed by normalization after a finite field extension, supplies parameters reducing to zero. The resulting local lifts have the prescribed factor discriminants. Their product proves the corrected lifting assertion when $p>e_i$ for every factor.
\end{proof}

\begin{lemma}[Lifting a prescribed local algebra]\label{lemma-locallift}
Let $k$ be algebraically closed of characteristic $p>0$, $R=W(k)$, and let $A$ be a product of complete discrete valuation rings finite free over $k[[t]]$, of rank $n$, with \'etale generic algebra. There is a finite free $R[[t]]$-algebra $\mathcal A$ of rank $n$ reducing to $A$, whose factors are $R[[s]]$. If $d$ is the discriminant exponent of $A$, its trace discriminant $\delta(t)$ satisfies
\[
\delta(t)\bmod p=t^d\cdot\text{unit},
\qquad R[[t]]/(\delta(t))\text{ is free of rank }d\text{ over }R.
\]
At every $m\geq1$, the algebra $\mathcal A/p^m\mathcal A$ is finite \'etale after inverting $t$.
\end{lemma}

\begin{proof}
For each factor choose a uniformizer $s$ and its monic Eisenstein polynomial over $k[[t]]$. The factor is generated by $s$: the Eisenstein quotient is a discrete valuation ring with the prescribed residue field and fraction field, hence is its integral closure. Lift the polynomial coefficientwise to $R[[t]]$, keeping each nonleading coefficient divisible by $t$ and its constant coefficient divided by $t$ a unit. Its equation has the form
\[
s^e+tU(t,s)=0,\qquad U(0,0)\in R^\times.
\]
Formal implicit substitution solves uniquely for $t$ as a power series in $s$, with $t=s^e$ times a unit. The quotient is therefore $R[[s]]$. Its $t$-adic and $s$-adic topologies are cofinal, and the monic presentation gives freeness of rank $e$ over $R[[t]]$. A degree-one factor is lifted by the identity algebra. Taking the product gives $\mathcal A$.

Trace commutes with base change in a finite free algebra, so its discriminant reduces to $t^d$ times a unit. Weierstrass preparation over the complete discrete valuation ring $R$ writes $\delta(t)$ as a unit times a distinguished monic polynomial of degree $d$, proving the rank assertion. After inverting $t$ modulo $p^m$, its discriminant is a unit: its reduction modulo the nilpotent ideal $(p)$ is a unit. The trace criterion for a finite locally free algebra then gives \'etaleness. No local group action has been required to lift.
\end{proof}

\begin{lemma}[Finite-algebra patching at nilpotent levels]\label{lemma-patching}
Let $\mathcal E/R$ be a smooth projective curve over a complete discrete valuation ring, and let finitely many disjoint sections have formal parameters $t_b$. Write $R_m=R/\mathfrak m^m$, $\mathcal E_m=\mathcal E\times_RR_m$, and let $U_m$ be the complement of the sections. Suppose a finite locally free algebra is given on $U_m$, together with finite free algebras on the discs $R_m[[t_b]]$ and isomorphisms on $R_m((t_b))$. These data glue uniquely, up to the specified isomorphisms, to a finite locally free algebra on $\mathcal E_m$. Multiplication, unit and algebra homomorphisms are part of the gluing, and the construction is compatible with reduction in $m$.
\end{lemma}

\begin{proof}
Near each section choose an affine \(\Spec A\) on which its Cartier ideal is generated by \(t\). This \(t\) is a nonzerodivisor even over \(R_m\), and \(\widehat A=R_m[[t]]\). Beauville--Laszlo's theorem \citep[\S3, pp.~338--339; \S4, p.~340]{BeauvilleLaszlo} glues finite-projective modules from \(A[1/t]\), \(\widehat A\) and their identification over \(\widehat A[1/t]\); see also \citet[Theorem~15.92.16, Tag~0BP2; Lemmas~15.92.18--19, Tag~0BNI]{Stacks}. No reducedness is needed. The equivalence is fully faithful and respects tensor products, so it descends multiplication and unit, their identities, and algebra homomorphisms. Neighbourhoods of different sections intersect inside \(U_m\), where the identifications are already specified. Full faithfulness glues the resulting algebras globally and proves uniqueness and compatibility with reduction.
\end{proof}

\paragraph{Proof outline.} Choose one lift of each prescribed local algebra, use these same lifts for every global cover, and patch through the nilpotent thickenings of a lifted base. The base lift is supplied by \citet[Expos\'e~III, Theorem~7.3 and Corollary~7.4, pp.~85--86]{SGA1}. Their common discriminant controls the characteristic-zero count. Normalization ensures that distinct special covers remain distinct after passing to the geometric generic fibre.

\begin{proof}[Proof of Theorem~\ref{theorem-covers}]
Characteristic zero is Lemma~\ref{lemma-charzero}, since the completed algebras fix the discriminant $\sum_bd_b[b]$. Suppose now that $\operatorname{char}k=p>0$ and the fibre is nonempty. Set $R=W(k)$ and $K=\operatorname{Frac}R$.

\emph{Fixing all lifting data.}
Choose once a smooth projective lift $\mathcal E/R$ of $E$. Such a lift exists for every smooth proper curve \citep[Expos\'e~III, Corollary~7.4]{SGA1}. The deformation obstruction lies in $H^2(E,T_E)=0$, and an ample line lifts because $H^2(E,\OO_E)=0$; algebraization with that line gives the projective lift. The same unobstructedness is recorded in \citet[Tags~0DZQ and 0DZT]{Stacks}. Lift the points of $B$ to disjoint sections. Smoothness gives compatible lifts through all $R/p^m$, and completeness gives sections over $R$. Formal smoothness supplies coordinates $R[[t_b]]$ lifting the chosen special-fibre parameters.

At each $b$, use Lemma~\ref{lemma-locallift} to fix one algebra $\mathcal A_b$ lifting $A_b$. Denote its discriminant by $\delta_b(t_b)$. These choices depend only on the target and the prescribed local algebras, and are held fixed for all covers being counted.

\emph{Lifting an arbitrary member of the fibre.}
Take a cover $C\to E$ in the fibre and choose isomorphisms of its completed algebras with the $A_b$. The cover on $U_1=E\setminus B$ is finite \'etale. It has compatible lifts to finite \'etale covers on every $U_m$, and every specified isomorphism on a reduction lifts uniquely \citep[Lemma~58.8.3, Tag~0BQB]{Stacks}. On each disc use the fixed algebra $\mathcal A_b/p^m$. On the punctured disc it is finite \'etale by Lemma~\ref{lemma-locallift}. The chosen special-fibre identification therefore lifts uniquely to an identification with the restriction from $U_m$ over $R_m((t_b))$. These identifications are compatible in $m$ by uniqueness.

Lemma~\ref{lemma-patching} gives compatible finite locally free maps
\[
f_m:\mathcal C_m\longrightarrow\mathcal E_m
\]
of rank $n$, with the original special fibre and the fixed completed local algebras. The finite-cover form of Grothendieck existence algebraizes them to a finite map $f_R:\mathcal C\to\mathcal E$ with $\mathcal C$ proper over $R$ \citep[Lemma~30.28.2, Tag~09ZT]{Stacks}. This statement includes multiplication and unit: apply coherent formal existence to the finite algebras and full faithfulness to their operations.

The algebraized map is locally free of rank \(n\) along the closed fibre, by faithful flatness of completion. Its nonfree locus is closed and proper over \(R\), so if nonempty its image would meet the closed point; it is therefore empty. Thus \(\mathcal C\) is \(R\)-flat. The fibrewise smoothness criterion gives smoothness near the special fibre, and the same proper-closed-locus argument gives smoothness everywhere.

\emph{The common discriminant.}
The trace determinant defines an effective Cartier divisor $\Delta$ on $\mathcal E$. Its reduction is the nonzero discriminant of the generically \'etale special-fibre map. Consequently it has no vertical component, and it has finite fibres over $R$. It is proper and quasi-finite over $R$, hence finite. It is $R$-flat: locally its equation has nonzero reduction in the regular special-fibre local ring, so the quotient has no $p$-torsion. Its degree is its special-fibre length,
\[
\deg_R\Delta=\sum_bd_b=D.
\]
For $D=0$ this is the empty divisor.

At every nilpotent level, the discriminant ideal is the unit ideal on $U_m$ and is the fixed ideal $(\delta_b(t_b))$ on each formal disc. Full faithfulness of module gluing identifies these ideals, together with their inclusions in $\OO_{\mathcal E_m}$, for every member of the fibre. Full faithfulness of proper coherent formal existence then identifies their algebraizations. Thus $\Delta$ is independent of the cover. Its existence is provided by any one of the constructed covers; we have not assumed that an arbitrary collection of formal divisors is already algebraic on the chosen target.

\emph{Injecting special classes into geometric generic classes.}
Choose one constructed lift for each special-fibre isomorphism class. Suppose two lifts become isomorphic as covers of $\mathcal E_{\overline K}$. The isomorphism is defined over a finite extension $K'/K$. The integral closure $R'$ of the complete discrete valuation ring $R$ in $K'$ is a finite complete discrete valuation ring, with residue field still $k$. After this base change both source models are smooth over $R'$, hence regular and normal, and are finite over $\mathcal E_{R'}$.

Each is the normalization of the target in its generic finite algebra. Indeed, an element of that generic algebra integral over the target is also integral over its finite source algebra, so belongs to the source by normality. This reasoning applies component by component and does not require geometric generic connectedness. Uniqueness of normalization therefore extends the generic isomorphism to an isomorphism of the two finite covers over $R'$. Reduction gives an isomorphism of the original covers over $E$. Different special classes consequently give different geometric generic classes.

All those generic covers have the same genus-$h$ target $\mathcal E_{\overline K}$ and discriminant $\Delta_{\overline K}$ of degree $D$. Lemma~\ref{lemma-charzero} bounds their number by $(n!)^{2h}n^{2D}$, proving the theorem. The argument includes the empty boundary and the zero discriminant. Finally, $n!\leq n^n$ gives the stated $n^{O_{h,c}(n)}$ bound when $D\leq cn$.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved the results, wrote the bounded-twist repair of Lemma~\ref{lemma-transfer} with its application budgets, and wrote the paper. Gemini~4 Neon (Google) at extra high effort diagnosed the missing external-twist hypothesis and supplied the rank-one counterexample in Lemma~\ref{lemma-transfer}, and proofread the whole paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\end{document}